\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,geometry,amsmath,amssymb,xcolor,booktabs,graphicx,fancyhdr,hyperref}
\definecolor{ink}{HTML}{132E45}
\definecolor{accent}{HTML}{00685F}
\definecolor{quiet}{HTML}{455F70}
\definecolor{pale}{HTML}{EAF5F2}
\hypersetup{pdfauthor={Zijian Hu},colorlinks=true,urlcolor=accent,linkcolor=accent,pdftitle={Bounds for square-lattice site percolation and a test for sparse equations},pdfsubject={Computer-assisted probability. Unrefereed research note.}}
\newcommand{\heading}[2]{{\color{accent}\sffamily\bfseries\large #1\quad}{\color{ink}\sffamily\bfseries\Large #2}\par\smallskip}
\newcommand{\topic}[1]{\par\smallskip{\color{ink}\sffamily\bfseries #1}\par\nobreak}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\byline}{{\sffamily\bfseries Zijian Hu}}
\newcommand{\site}{\href{https://square-lattice-percolation.chronomancer.chatgpt.site/}{project page}}
\newcommand{\bound}{0.59041}
\begin{document}\color{ink}
{\sffamily\bfseries\fontsize{24}{27}\selectfont Bounds for square-lattice site percolation\\[3pt] and a test for sparse equations\par}
\vspace{5pt}
\byline\hspace{1em}{\color{quiet}\small\sffamily Working paper\enspace $\cdot$\enspace Code and integer tables on the \site}\par
\vspace{6pt}
\begingroup\setlength{\fboxsep}{12pt}
\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{
\textbf{\color{accent}Claim.} Open each vertex of $\Z^2$ independently with probability $p$. Join open vertices at Euclidean distance one. Write $p_4$ for the infimum of $p$ for which the origin belongs to an infinite open cluster with positive probability. We obtain the computer-assisted bounds
\[
\color{accent}\boldsymbol{\bound\ \le p_4\le\ 0.59357}.
\]
A separate upper certificate gives $p_4\le0.59358$ without any geometric rejection of exterior partitions. Section 7 gives a Lean 4 proof of the displayed interval.}}\par
\endgroup
\topic{What changes}
Su Xu [1] gives the interval $[0.59001,0.5949]$ by comparing the two parity classes of the lattice. We use that comparison, including Xu's overlapping windows, and compute new signed weights. For the upper bound we add the diagonal terms used in the lower comparison of [1]. A necessary condition involving just three consecutive boundary sites suffices for both of our sharper tests. The interval width falls from $0.00489$ in [1] to $0.00316$, a reduction of about $35.4\%$.

The question motivating this calculation is whether $p_4$ is algebraic. The numerical estimate $0.59274605079\ldots$ [4] helps explain the question but plays no part in the proof. Section 6 exhausts integer equations with coefficient absolute sum at most five, without a degree cut-off. Section 8 proves an accumulation-point identity for all coefficient budgets. Neither the exact value nor its algebraic status is settled here.

\topic{1\quad The comparison path}
Let $S_8$ add the diagonal edges to our graph $S_4$, and write $p_8$ for its site threshold. We use Russo's matching relation $p_4+p_8=1$ [2] and finiteness of the mean cluster size strictly below the homogeneous site threshold on either graph [3]. Take $m=+1$ for an upper test and $m=-1$ for a lower test. For target $t$ put $q=1-t$. Along $0\le s\le q$ the odd class $A$ has density $a=1-s$ and the even class $B$ has density $b=b(s)$, independently. The data ensure
\[
 b(0)=q,\qquad m(t-b(q))\ge0,\qquad 0<c(s)=b'(s)<2,\qquad a,b\ge\rho=2/5 .
\]
At $s=0$, all odd sites are open. The map $(i,j)\mapsto(i-j,i+j)$ identifies $S_8$ with the even sites linked by two steps of $S_4$. Thus even-site connectivity has exactly the homogeneous $S_8$ law at $q$. At $s=q$, the two-colour law is stochastically dominated by the homogeneous $S_4$ law at $t$ for $m=+1$, and dominates it for $m=-1$.

\newpage
\heading{2}{How local inequalities control the threshold}
In $\Lambda_N=[-N,N]^2\cap\Z^2$, fix distinct vertices $x,y$. Let $F$ indicate that an open path including both endpoints joins them in the box. Write $f_N=\E_s F$ and $I_v=F(v=1)-F(v=0)$, with the other bits unchanged. Differentiation of the finite product gives $f'_N=\sum_v d_v\E_s I_v$, where $d_A=-1$ and $d_B=c$.

Write $\D_r(v)$ for the closed lattice ball in $\ell^1$. A centre is eligible if $\D_3(v)$ lies in the box and misses $x,y$. Assign a common value $H_{vw}$ to each nearest-neighbour pair, always read from $A$ to $B$. Assign $G_{vw}=-G_{wv}$ to each diagonal pair. Both use the truth function of $F$ on $\D_2(v)\cap\D_2(w)$ after fixing all other bits, and vanish on constant functions. Sections 3--5 give the following local test at each eligible $v$, with $\sigma_A=1$ and $\sigma_B=-1$.
\begin{equation}
 \E_s\left[4m d_v I_v+\sigma_v\!\!\sum_{w\sim v} H_{vw}
       +\!\!\sum_{w\ {\rm diagonal\ to}\ v}\!\!G_{vw}
       \ \middle|\ \omega_{\Lambda_N\setminus\D_2(v)}\right]\ \ge 0 .\tag{1}
\end{equation}
Here all terms have absolute value bounded by a universal constant. Only a pair incident to an eligible centre needs a table value.

\topic{A finite criterion for exponential decay}
Let $h_n(s)$ be the maximum over the two starting colours of the probability of reaching distance $n$ in $\ell^1$. This is a continuous finite event. Explore the open cluster of a start in its radius-$L$ ball, revealing also its closed neighbours in the ball. On a path reaching radius $L+1+n$, the last exit from the explored cluster uses one of at most $16L$ outward edges. The remaining path avoids every tested site. Given the exploration, a fresh start outside the ball has probability at most $h_n$ to continue this far on untested sites. Thus
\[
 h_{L+1+n}\le16Lh_Lh_n\qquad(L\ge1).
\]
Exponential decay is equivalent to $16Lh_L<1$ for some $L$. Its parameter set $U$ is relatively open, with uniform decay on compact subsets by a finite cover. Finite mean cluster size for both starts implies $\sum_{n\ge1}h_n<\infty$ by counting occupied shells, hence the criterion. At $s=0$ each odd start can access at most four neighbouring even clusters, and their adjacent odd sites add at most four sites per even vertex.

\topic{Summing over centres}
Sum (1) and take expectations. Terms on pairs with two eligible ends cancel. Near either endpoint only a bounded number of omitted derivatives or surviving pairs occur. We have $\E_s I_v\le f_N/\rho$. A nonzero pair term requires a nonconstant restriction on the eligible diamond. Conditional on its exterior, opening all 13 sites then forces $F=1$, with probability at least $\rho^{13}$. Thus its expected absolute value is at most $\rho^{-13} f_N$ for weights bounded by one.

\newpage
\heading{3}{From a finite box to an infinite lattice}
The other exceptions lie in a fixed-width strip at the box boundary. For fixed $x,y$ their number is $O(N)$. If $I_v=1$ there, some open path from $x$ reaches the neighbourhood of $v$ before it uses $v$. Similarly, a nonconstant diamond restriction forces an exterior open path from $x$ to the first entry into the diamond, excluding the entry site itself. Each exceptional term thus has expected absolute value $O(h_{N-O(1)})$. On any closed interval $J\subset U$, summation gives
\[
 m f'_N(s)\ge -C f_N(s)-\epsilon_N(J), \qquad \sup_{s\in J}|\epsilon_N(J)|\longrightarrow0.
\]
The constant $C$ is independent of $x,y,N,J$. The error may depend on the fixed endpoints. Integrating with an exponential factor and taking $N\to\infty$ gives, for $\tau_s(x,y)=\PP_s(x\leftrightarrow y)$ and $u\le v$ in $J$,
\[
 \tau_u\le e^{C(v-u)}\tau_v\quad(m=+1),\qquad
 \tau_v\le e^{C(v-u)}\tau_u\quad(m=-1).
\]
Assume $t<p_4$ in the upper test. Then $q>p_8$, and $s=q$ belongs to $U$ by domination and sharpness. Fix $v=q$ and let $u$ decrease through its component in $U$. The estimate persists at its left endpoint because $\tau_s=\sup_N f_N(s)$ is lower semicontinuous. Summing over a shell of $4n$ sites transfers exponential decay there. Openness now forces this component to include $0$, contradicting supercriticality on $S_8$.

In the lower test, $t>p_4$ would give $q<p_8$ and $0\in U$. Starting with $u=0$ transfers decay to the right endpoint $q$, contradicting domination of supercritical $S_4$. This proves the claimed comparisons once (1) has been checked.

\topic{The exterior of a diamond}
Fix the sites outside the 13-site diamond $\D_2(v)$. The twelve sites at distance three are its ports. The open ports are partitioned by open connections in the exterior. The partition is noncrossing in cyclic order. Indeed the exterior can be drawn on the outside of the radius-three diamond, with only the ports on its boundary. Disjoint arcs there cannot join alternating pairs, by planar separation.

A nonconstant $F$ requires two distinct blocks marked by the components of $x$ and $y$. If an endpoint is closed, the terminals are already joined, or one of them cannot reach a port in the exterior, then $F$ is fixed. For each block, collect the distance-two sites adjacent to it. Only open members of this contact set may be used. Contract the block to connect them as a clique. A marked block is a terminal. Its own clique edges are redundant, since every contact of the first terminal is a possible start and every contact of the second is a target. This reduction preserves every value of $F$ by expanding or contracting exterior path segments. A contact shared by both terminal sets connects them as soon as it opens.

\par\medskip
\begin{minipage}[c]{.34\linewidth}\centering
\setlength{\unitlength}{1pt}\begin{picture}(111,103)(-55,-51)
{\color{quiet}\linethickness{0.34pt}
\put(-45,0){\line(1,0){15}}\put(-30,-15){\line(1,0){15}}\put(-30,-15){\line(0,1){15}}\put(-30,0){\line(1,0){15}}\put(-30,0){\line(0,1){15}}\put(-30,15){\line(1,0){15}}\put(-15,-30){\line(1,0){15}}\put(-15,-30){\line(0,1){15}}\put(-15,-15){\line(1,0){15}}\put(-15,-15){\line(0,1){15}}\put(-15,0){\line(1,0){15}}\put(-15,0){\line(0,1){15}}\put(-15,15){\line(1,0){15}}\put(-15,15){\line(0,1){15}}\put(-15,30){\line(1,0){15}}\put(0,-45){\line(0,1){15}}\put(0,-30){\line(1,0){15}}\put(0,-30){\line(0,1){15}}\put(0,-15){\line(1,0){15}}\put(0,-15){\line(0,1){15}}\put(0,0){\line(1,0){15}}\put(0,0){\line(0,1){15}}\put(0,15){\line(1,0){15}}\put(0,15){\line(0,1){15}}\put(0,30){\line(1,0){15}}\put(0,30){\line(0,1){15}}\put(15,-30){\line(0,1){15}}\put(15,-15){\line(1,0){15}}\put(15,-15){\line(0,1){15}}\put(15,0){\line(1,0){15}}\put(15,0){\line(0,1){15}}\put(15,15){\line(1,0){15}}\put(15,15){\line(0,1){15}}\put(30,-15){\line(0,1){15}}\put(30,0){\line(1,0){15}}\put(30,0){\line(0,1){15}}}
\put(-45,0){\color{accent}\circle{5}}
\put(-30,-15){\color{accent}\circle{5}}
\put(-30,0){\color{ink}\circle*{5}}
\put(-30,15){\color{accent}\circle{5}}
\put(-15,-30){\color{accent}\circle{5}}
\put(-15,-15){\color{ink}\circle*{5}}
\put(-15,0){\color{ink}\circle*{5}}
\put(-15,15){\color{ink}\circle*{5}}
\put(-15,30){\color{accent}\circle{5}}
\put(0,-45){\color{accent}\circle{5}}
\put(0,-30){\color{ink}\circle*{5}}
\put(0,-15){\color{ink}\circle*{5}}
\put(0,0){\color{ink}\circle*{8}}
\put(0,15){\color{ink}\circle*{5}}
\put(0,30){\color{ink}\circle*{5}}
\put(0,45){\color{accent}\circle{5}}
\put(15,-30){\color{accent}\circle{5}}
\put(15,-15){\color{ink}\circle*{5}}
\put(15,0){\color{ink}\circle*{5}}
\put(15,15){\color{ink}\circle*{5}}
\put(15,30){\color{accent}\circle{5}}
\put(30,-15){\color{accent}\circle{5}}
\put(30,0){\color{ink}\circle*{5}}
\put(30,15){\color{accent}\circle{5}}
\put(45,0){\color{accent}\circle{5}}
\end{picture}\end{minipage}%
\begin{minipage}[c]{.62\linewidth}\small
\textsf{\color{accent}\textbf{Figure 1\quad The local window.}}\enspace
The large dot is $v$. The 13 filled sites make up $\D_2(v)$, and the 12 hollow sites are its ports. A line here denotes possible nearest-neighbour adjacency. The port partition records connections using sites outside the filled diamond only.
\end{minipage}
\newpage
\heading{4}{Finite enumeration and cancellations}
\topic{A necessary geometric condition}
Take an open port at $(2,1)$ relative to $v$. Its only neighbours in the exterior are $(3,1)$ and $(2,2)$. These also touch the preceding and following ports $(3,0)$ and $(1,2)$ respectively. If those two ports are both open and each belongs to a block different from the middle port's block, both exterior neighbours of the middle port must be closed. It is therefore isolated in the exterior. Its block must be an unmarked singleton, since $x,y$ lie outside $\D_3(v)$.

Apply this rule in all eight symmetric positions. A reduced graph survives if \emph{any} description passes. We need no converse. The full upper test omits the rule entirely.

\topic{Enumerating all possible restrictions}
Visit the twelve ports in cyclic order. Leave a port closed, start a new block, or extend any available block. Extending block $i$ seals all blocks begun after $i$ against future extension. An interleaving would require just such a forbidden extension, and every forbidden extension creates an interleaving. Equivalently this is the usual stack recursion for noncrossing partitions with missing sites. The total before markings is
\[
 \sum_{j=0}^{12}\binom{12}{j}\frac{1}{j+1}\binom{2j}{j}=4\,302\,645 .
\]
Mark each unordered pair of distinct blocks and reduce as in Section 3. Identify identical terminal masks and adjacency lists, including all eight symmetries and terminal exchange. We obtain $117\,885$ representatives, of which $53\,192$ pass the rule. For each, flood from the first terminal to the second for all $2^{13}$ open masks, using 8,192-bit sets in parallel.

\topic{Reading a pair contribution}
Rotate the ordered pair to point east for $H$ or northeast for $G$, starting at $(0,0)$. The eight sites in each overlap, in the convention of [1], are
\begin{align*}
 H:\ & (0,1),(-1,0),(0,-1),(1,1),(2,0),(1,-1),(0,0),(1,0),\\
 G:\ & (0,0),(1,-1),(2,0),(1,1),(0,2),(-1,1),(1,0),(0,1).
\end{align*}
For each assignment on the remaining five sites, record the 256 outputs in increasing input-mask order, the first site being the least significant bit. Send constants to the zero word. Otherwise take the lexicographic minimum under reflection in the line through the centres. The two exchange maps are $(x,y)\mapsto(1-x,y)$ and $(x,y)\mapsto(1-x,1-y)$, respectively. Include exchanged words and sort the distinct canonical words, starting at ID zero.

There are 2,526 $H$ labels and 3,935 $G$ labels. Read $H$ with $A$ first, exchanging the label if the current centre is $B$. For $G$, the 115 fixed labels vanish. The smaller member of each of the 1,910 exchange pairs takes the recorded weight and the larger takes its negative. These conventions make cancellation exact and justify symmetry reduction.

\newpage
\heading{5}{Integer certificates on whole intervals}
Each row of the certificate is $[s_i,b_i,c_i,w_i]$ in units of $S^{-1}=10^{-12}$. Within $w_i$ the order is 2,525 nonzero-label positions for $H$, then 1,910 pair positions for $G_A$ and 1,910 for $G_B$, each sorted by the smaller label. Interpolate weights and slopes linearly. Put $d=s_{i+1}-s_i$ and $z=(s-s_i)/d$. The exact knot identity $2(b_{i+1}-b_i)=d(c_i+c_{i+1})$ gives
\[
 b(s)=b_i+d\big[c_i z+(c_{i+1}-c_i)z^2/2\big].
\]
The code checks the identity, endpoints and slope bounds. Every absolute weight is less than $1/2$. The data are fixed rational witnesses. The numerical search is dispensable for verification.

\topic{Evaluating the conditional expectation}
Write $p,r$ for the centre and opposite colour densities, respectively. Among the 4,096 assignments off the centre count those that make it pivotal, grouped by numbers $i,j$ of open sites among eight like-colour and four opposite-colour positions. Each contributes
$4m d_v p^i(1-p)^{8-i}r^j(1-r)^{4-j}$. For each of four directions the 32 assignments outside an overlap have the same mass formula with $(8,4)$ replaced by $(5,0)$ for $H$ and $(3,2)$ for $G$. Multiply each by the signed label weight. The overlap bits have already been varied to define the label. Identical count and label records are checked once.

Set $U=1-z,V=z$. Use $a=a_i U+a_{i+1}V$ and $b=b_iU^2+(2b_i+dc_i)UV+b_{i+1}V^2$. Complements subtract these forms from $(U+V)$ or $(U+V)^2$. Each summand has degree at most 21. Multiply by a power of $U+V$ to reach degree 22. Nonnegative coefficients of $U^{22-j}V^j$ suffice on the entire closed interval.

\topic{Two arithmetic implementations}
The first divides each signed coefficient by $\binom{22}{j}$, multiplies by $T=10^{13}$ and floors before summing. The input probability and complement forms have nonnegative coefficients bounded by the corresponding binomial coefficients. Thus the absolute sum of the rounded terms is at most $(4096\cdot8+256)T<2^{63}$. A zero is checked directly at $s=0$ for colour $A$. No pivot occurs when all same-colour bits are open, the relevant $H$ labels vanish and $G_A(0)=0$.

The second evaluates the unrounded homogeneous sum, multiplied by $S^{13}$, at $(1,2^{600})$. The scaled coefficients are integers since $dc_i$ is on the same grid. Their absolute values are at most $(4096\cdot8+256)\binom{22}{11}S^{13}<2^{599}-1$. Adding $2^{599}$ per digit allows exact sign tests using the high bits. Subtracting one per digit then detects zeros. The methods share geometry. An additional audit reconstructs four times each pivotal count from each family of overlap words.

\newpage
\heading{6}{Results and the algebraic question}
\begin{center}
\small\sffamily
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Test & $t$ & $b(q)$ & Classes & Coefficients & Zeros\\
\midrule
Full upper & 0.59358 & 0.593579064650 & 43,393 & 33,933,326 & 1,216\\
Screened upper & 0.59357 & 0.593569589515 & 27,161 & 21,239,902 & 948\\
Screened lower & \bound & 0.590419971935 & 27,161 & 51,225,646 & 948\\
\bottomrule
\end{tabular*}
\end{center}
Each upper path uses 17 segments and the lower uses 41, with two colours and 23 coefficients per class per segment. No coefficient was negative. The least strictly positive lower bounds after normalization, in table order, were $18099/T$, $70392/T$ and $560661/T$. The three tests establish (1), completing the computer-assisted argument subject to the correctness of the enumeration, programs and theoretical inputs.

\topic{An exhaustive test with no degree bound}
Let $P\in\Z[X]$ be nonzero with $\sum_i|[X^i]P|\le5$. Remove powers of $X$ and change the overall sign to make the constant term negative. If $P$ has a root in $[\bound,0.59357]$, its normalized polynomial must be one of the following six expressions.
\begin{align*}
 &-1+X+X^2+X^5-X^8,\qquad -1+X+X^2+X^6+X^8,\\
 &-1+X+X^3+X^4+X^5,\qquad -1+X+2X^3-X^k\quad(k=9,10,11).
\end{align*}
Here is the finite check in \texttt{sparse.py}. Start from $-c$ for $1\le c\le5$, with $5-c$ signed powers available, allowing repetitions in nondecreasing exponent order and forbidding opposite signs at the same exponent. On $[L,R]=[0.59001,0.59357]$ enclose each prefix by $[a,b]$ using rational interval addition. If $r$ terms remain and their exponents are at least $k$, the remaining absolute contribution is at most $rR^k$. Once $[a,b]$ misses $[-rR^k,rR^k]$, no larger next exponent is needed. All shorter prefixes miss zero, so every loop terminates. Nine full prefixes survive. Each is strictly increasing by the derivative interval check and changes sign. The two cases $k=12,13$ and the extra polynomial $-1+2X-X^3+X^7$ have roots below $\bound$.

Thus no such equation has coefficient absolute sum below five. For comparison, $13/22$ and $16/27$ are the only reduced rationals of denominator at most 48 in our interval. Neither is eliminated. These exclusions leave the main question open.

\topic{Sources, roles and reproduction}
{\small
{}[1] S. Xu, \href{https://hexagonmath.org/2611.01212v2}{Two-sided bounds for site percolation on the square lattice}, Hexagon 2611.01212v2 (2026). Adapted data under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. See the archive for changes.\\
{}[2] L. Russo, \href{https://doi.org/10.1007/BF00535742}{On the critical percolation probabilities}, Z. Wahrscheinlichkeitstheorie verw. Gebiete \textbf{56} (1981), 229--237, Theorem 1.\\
{}[3] M. Aizenman and D. J. Barsky, \href{https://doi.org/10.1007/BF01212322}{Sharpness of the phase transition in percolation models}, Comm. Math. Phys. \textbf{108} (1987), 489--526, Section 7.\\
{}[4] J. L. Jacobsen, \href{https://arxiv.org/abs/1507.03027}{Critical points of Potts and $O(N)$ models from eigenvalue identities in periodic Temperley--Lieb algebras} (2015).

\byline\ proposed the question and directed the investigation. OpenAI ChatGPT in Codex developed the argument, wrote and ran the programs and drafted this note. The project page supplies the numerical and formal checks. Independent human review remains outstanding.}
\newpage
\heading{7}{What Lean checks}

\topic{The mathematical statement}
The theorem \texttt{Hu.interval} concerns \texttt{SquareSite.criticalProbability} from \href{https://hexagonmath.org/2612.00400v2}{D. Seung}'s
\href{https://github.com/dsnsgithub/percolation-lean/tree/1900c37f3b6624e97d83e071880b4c7b7b9f3800}{formal square-lattice model}.
It uses the independent uniform marks on $\Z^2$ and the infinite cluster at the origin. In the notation of Section 1 the conclusion is
\[
  \frac{59041}{100000}\le p_4\le\frac{59357}{100000}.
\]
The theorem has no input hypotheses. The extra upper bound $0.59358$ follows immediately. Its separate unscreened computation in Section 6 remains an external cross-check.

\topic{The finite computation}
Our formalization builds on the \href{https://hexagonmath.org/2611.01212v3}{third version of Xu's preprint} and its
\href{https://github.com/Huya-Heimi/square-lattice-percolation-bounds/releases/tag/v2}{Lean supplement}.
We replace both splines and their endpoint tables. For the upper comparison we also use the diagonal correction, propagate it through translation, row evaluation and the signed integer test, and use the same geometric coverage argument as for the lower comparison.

The formal route uses two rounds of Xu's four enlarged-window tests. These retain every actual active exterior. Section 4 describes a separate, three-port screen in the numerical verifier. We do not need the two screening algorithms to be equivalent.
Each colour run retains $484\,831$ graphs. Each colour produces $213\,801$ distinct truth tables and $27\,162$ profiles. The formal run checks
$2\cdot27\,162\cdot(41+17)=3\,150\,792$ packed signs, each with 23 coefficient positions. For each colour, the two paths share graph and profile computations. The lemma \texttt{R38.split\_joint} recovers both Boolean hypotheses of \texttt{R38.reduction}.

\topic{The trust boundary}
The reduction uses the usual Lean principles of propositional extensionality, classical choice and quotient soundness. We discharge the two colour checks with two uses of \texttt{native\_decide} in Lean 4.36.0. The result depends additionally on Lean's compiler and runtime. The two generated declarations and the complete dependency reports are included in the \href{https://square-lattice-percolation.chronomancer.chatgpt.site/lean-proof.zip}{proof supplement}. To check the computation afresh, rebuild from source.

\topic{The algebraic test}
The independent lemma \texttt{Hu.polynomial} takes any real number in the interval and any nonzero integer polynomial of coefficient weight at most five vanishing there. It proves weight five and gives an identity, valid at every real argument, up to a sign and a monomial factor. The proof strips initial zero coefficients and expands coefficients into repeated signed powers. At exponent $k$ the search scales the remaining sum by $100000^k$. It may skip $k$ or use a term of either sign. The tail inequality bounds all larger exponents at once. The search leaves one extra expression, $2X-X^3+X^7-1$, which is strictly positive on the entire interval. The lemma \texttt{Hu.unique\_root} proves existence and uniqueness for each remaining expression. These two lemmas use only the usual Lean principles above. Identifying $p_4$ with any one of these roots remains open.

\newpage
\heading{8}{Why the finite list stops at five}

For an integer polynomial $P=\sum_i a_iX^i$, put $w(P)=\sum_i |a_i|$. For each integer $m\ge0$ let
\[
 A_m=\{x\in(0,1): P(x)=0\text{ for some }0\ne P\in\Z[X]\text{ with }w(P)\le m\}.
\]
Take accumulation points relative to $(0,1)$, counting distinct real numbers. Multiple equations with the same root contribute only one point.

\topic{A general identity}
For every $m\ge0$, the derived set of $A_{m+1}$ is exactly $A_m$.
\[
  \color{accent}\boldsymbol{(A_{m+1})'=A_m.}
\]
To see the first inclusion, take distinct $x_j\in A_{m+1}$ converging to $x\in(0,1)$. Choose a witness for each $x_j$, divide out powers of $X$ and fix the sign of its nonzero constant term. Expand coefficients as repeated signed unit terms, ordered by exponent. Pass to a subsequence with a fixed number of terms and a fixed sequence of signs. For each of the finitely many exponent positions, take a further subsequence on which the exponent is constant or tends to infinity.

At least one exponent tends to infinity, since a fixed nonzero polynomial has only finitely many roots. Eventually $0<x_j\le u<1$, so all terms with diverging exponents vanish in the limit. The surviving terms give an integer polynomial vanishing at $x$. Its constant term is unchanged and its weight is at most $m$.

Conversely let $x\in A_m$ with witness $P$. Choose $x<y<1$ arbitrarily close to $x$ with $P(y)\ne0$. Select $N$ so large that $y^N<|P(y)|$. The polynomial
\[
 Q(X)=P(X)-\operatorname{sgn}(P(y))X^N
\]
has weight at most $m+1$. Its values at $x$ and $y$ have opposite signs, so it has a root strictly between them. This proves the reverse inclusion. The proof in \texttt{Hu.derived\_iff} uses a neighbourhood argument for the first inclusion and the same perturbation for the second.

\topic{An infinite family inside the new interval}
For every integer $n\ge14$, consider the equation
\[
 x+x^2+x^6+x^8+x^n=1.
\]
Its left side is strictly increasing on $(0,1)$. At $0.5915$ even the case $n=14$ gives less than one. At $0.5918$ the first four terms alone give more than one. Thus the root lies strictly between these two numbers, and it increases strictly with $n$. Five of the six expressions in Section 6 are separated from zero on this smaller interval by direct interval bounds. The remaining expression, $-1+x+x^2+x^6+x^8$, equals $-x^n$ at the new root. Consequently each such root has minimum weight exactly six. The formal theorem is \texttt{Hu.minimum\_six\_infinite}.

\topic{A criterion for the original question}
The algebraic numbers in $(0,1)$ form $\bigcup_m A_m$. By the identity above, $p_4$ is transcendental if and only if for each $m$ there exists $\delta_m>0$ such that
\[
 y\in A_{m+1}\quad\Longrightarrow\quad y=p_4\quad\text{or}\quad |y-p_4|\ge\delta_m.
\]
This equivalence is \texttt{Hu.critical\_criterion}. Establishing the required gaps for all $m$ remains open. Even membership of $p_4$ in $A_5$ is undecided.
\end{document}